\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,microtype}
\usepackage[letterpaper,textwidth=6.02in,textheight=8.82in,
            centering,headheight=15pt,headsep=17pt]{geometry}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,69,99}
\usepackage[colorlinks=true,allcolors=ink,
  pdftitle={An explicit bound for three-petal sunflowers},
  pdfauthor={Yaoran Yang and Yutong Zhang},
  pdfsubject={An explicit exponential bound for three-petal sunflowers}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{conjecture}{Conjecture}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\kk}{\overline{\mathbb F}_2}
\newcommand{\F}{\mathcal F}
\newcommand{\W}{\mathcal W}
\newcommand{\T}{\mathcal T}
\newcommand{\R}{\mathcal R}
\newcommand{\D}{\mathsf D}
\newcommand{\G}{\mathsf G}
\newcommand{\1}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ent}{\operatorname{Ent}}
\newcommand{\eps}{\varepsilon}
\newcommand{\cl}[1]{\mathsf{#1}}
\newcommand{\LZ}{\mathsf{LZZ}}
\newcommand{\hd}{h_{\mathrm d}}
\title{An explicit bound for three-petal sunflowers}
\author{Yaoran Yang}
\author{Yutong Zhang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\email[Yaoran Yang]{\href{mailto:yangyaoran@stu.scu.edu.cn}{yangyaoran@stu.scu.edu.cn}}
\email[Yutong Zhang]{\href{mailto:yutongzhang@stu.scu.edu.cn}{yutongzhang@stu.scu.edu.cn}}
\date{}
\begin{document}
\begin{abstract}
Every family of at least $2^{32k}$ distinct $k$-element sets contains
three whose pairwise intersections coincide. We reduce the problem to families of words and
place one mark on a tree for each possible letter in each column.
At a repeated letter, cancellation in characteristic two forces
agreement. A harmonic inequality moves the marks to the tips of
the tree. Counting their locations as the alphabet grows gives a
bound independent of the alphabet size.
\end{abstract}
\maketitle

\section{The bound}\label{sec:bound}

A \emph{three-petal sunflower} consists of distinct sets $A,B,C$ with
\[
                         A\cap B=B\cap C=C\cap A .
\]
The common intersection may be empty. Write $f(3,k)$ for the least
integer $s$ such that every family of $s$ distinct $k$-element sets on
any finite ground set contains a three-petal sunflower.

\begin{theorem}\label{th:main}
For every positive integer $k$ we have $f(3,k)\le 2^{32k}$.
\end{theorem}

Erd\H{o}s and Rado \cite{ER} asked whether the sunflower threshold
grows at most exponentially in the set size for each fixed number of
petals. Alweiss, Lovett, Wu and Zhang \cite{ALWZ} obtained a
polylogarithmic base in $k$, and Rao \cite{Rao} gave a coding
argument for a logarithmic base. OpenAI \cite[Theorem~1.1]{OA}
proved the fixed-petal conjecture using the asymptotic spectrum
of tensors. We give an explicit base for three petals.

As in \cite{OA}, the proof tests for repeated letters. We put a word
at the short tip of each of three branches and another word on
each long edge. A letter repeated among the short tips forces all
six words to use it in that column. The test consumes one mark per
column. We move these marks to the tips, adding them to the marks at
unused letters. A potential on the counts then telescopes over
alphabet sizes. The tree prices used in this argument
come from the spectral geometry of OpenAI \cite{Geo,MM} and Grenfell
\cite{Gren}.

\subsection*{Words and sets}
All logarithms are to base two. A triple of words is \emph{legal}
if the entries in each column are all equal or all distinct.
Let $N_q(k)$ be the largest size of a family in $[q]^k$ in which
every legal triple is constant. Triples are ordered and repetitions
are allowed. Put
\[
                 b=\sup_{q,k\ge1}\frac{\log N_q(k)}{k}.
\]

\begin{lemma}\label{lem:fill}
If $b<\infty$, every sunflower-free family $\F$ of $k$-sets has
$|\F|\le 2^{kb}$.
\end{lemma}
\begin{proof}
We may assume $\F\ne\varnothing$ and the ground set has size $n>k$.
Take $d$ consecutive blocks of $n$ positions each. In each block choose
a member of $\F$ independently and write a new letter on its positions.
Fill the remaining $d(n-k)$ positions in order with $n-k$ concatenated
words from an optimal family in $[q]^d$.

In a legal triple no position has the new letter exactly twice. Thus
the three chosen sets in each block have equal pairwise intersections.
They coincide, since three distinct sets are forbidden and if two
coincide then the third contains them and has the same size. The
fillings now align and also coincide. The construction is injective, so
\[
              |\F|^d N_q(d)^{n-k}\le N_{q+1}(dn)\le 2^{dnb}.
\]
Take logarithms, divide by $d$ and take the supremum over $q,d$.
\end{proof}

\section{Prices on a tree}\label{sec:tree}

Join a center $o$ to $p_1,p_2,p_3$ by stems of length $g=3/4$.
At each $p_i$ attach a short edge of length $1$ ending at $a_i$
and a long edge of length $3$ ending at $b_i$. Write
\[
 S=\{o\}\cup\{p_i,a_i,b_i:1\le i\le3\},\qquad
 U_m=\{a_i,b_i:i\ne m\}.
\]

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick, font=\small]
 \coordinate (o) at (0,0);
 \fill (o) circle(1.8pt) node[above left] {$o$};
 \foreach \i/\ang in {1/90,2/210,3/330}{
  \coordinate (p\i) at (\ang:1.12);
  \coordinate (a\i) at ([shift={({\ang+53}:1.04)}]p\i);
  \coordinate (b\i) at ([shift={({\ang-27}:1.87)}]p\i);
  \draw (o)--(p\i)--(a\i);
  \draw[ink,line width=1.7pt] (p\i)--(b\i);
  \fill (p\i) circle(1.9pt);
  \fill (a\i) circle(1.9pt);
  \fill (b\i) circle(1.9pt);
  \node at ([shift={({\ang+53}:.35)}]a\i) {$a_{\i}$};
  \node at ([shift={({\ang-27}:.35)}]b\i) {$b_{\i}$};
 }
 \node[right] at (p1) {$p_1$};
 \node[above,xshift=-5pt,yshift=2pt] at (p2) {$p_2$};
 \node[above,xshift=5pt,yshift=2pt] at (p3) {$p_3$};
\end{tikzpicture}
\caption{The three short tips choose words independently.
Each heavy edge carries a word shared by its two endpoints.}
\label{fig:tree}
\end{figure}

We work over $\kk$. A register is a tensor factor with a specified
basis. We group registers at the same site, so a local map may act
jointly on all of them. A site knows a label if the label is a
function of its basis entry. It can then append the label or use it
to control a local map. Sums over choices have coefficient one in
$\kk$. Probabilities below are real and are used only for counting
and averaging.

We record the spectral facts we need. On a finite list of sites
of positive diameter a logarithmic price is a positive multiple of
the logarithm of a spectral point for tensor restriction. Thus $h(0)=-\infty$, nonzero tensors have
nonnegative price, products add prices, and local linear maps cannot
increase price. Compatible prices agree on smaller lists after adding
trivial registers, and coincident registers are grouped. At one site
the price of every nonzero tensor is zero.

For a nonempty set $V$ a common label is the tensor
$\G_V(M)=\sum_{j=1}^{M}\bigotimes_{v\in V}[j]_v$, where $[j]_v$
is a basis vector at $v$. We call $\D(V)$ the width of $V$ and use prices satisfying
\begin{equation}\label{eq:width}
 h(\G_V(M))=\D(V)\log M,\qquad
 \D(V)=4\max_{\mu}\sum_e\ell_e t_e(1-t_e).
\end{equation}
Here $\mu$ is a probability on $V$, $\ell_e$ is the edge length and
$t_e$ is the mass on either side of $e$. The objective is twice the
expected distance between independent samples from $\mu$. A two-site
label, called a \emph{wire}, costs the distance per bit.

For $B=\{b_1,b_2,b_3\}$ we have
\begin{equation}\label{eq:ten}
                         \D(B)=\D(S)=10 .
\end{equation}
Indeed, under the uniform law on $B$ the mean distance from every
tip is five and from each remaining site is at most five. The first
variation in any feasible direction is therefore nonpositive, which
suffices by concavity in \eqref{eq:width}. Likewise, a center and
three points at distance $u$ on different stems have width $8u/3$,
attained by the uniform distribution on the three points.

We use three rules for these prices.
\begin{enumerate}
\item On a list $V$ of positive width, $2^{h/\D(V)}$ adds on direct
sums with a summand label at every site, by the spectral point axiom.
Erasing the labels gives
\[
          h\Big(\sum_{j=1}^M T_j\Big)
             \le \max_j h(T_j)+\D(V)\log M .
\]
\item If a tensor already carries a common $M$-valued label on $V$,
copying the label to $W$ increases price by at most
$(\D(V\cup W)-\D(V))\log M$ \cite[Proposition~5.2]{Geo}.
Copies along paths joining holders are free, since the width
does not increase there. Indeed an interior mass can be split
between the two endpoints without decreasing the mean distance,
by convexity of distance along a path.
\item When several registers travel the same fraction of the way
along their respective geodesics and all others stay fixed, the
price is at most the corresponding linear interpolation of the
endpoint prices \cite[Proposition~3.3]{Geo}.
\end{enumerate}

The next property concerns one additional register of arbitrary
dimension. Write $X_y$ for the tensor with that register placed at $y$.

\begin{proposition}\label{prop:move}
There are compatible prices satisfying \eqref{eq:width} on $S$ and
its rational edge subdivisions for which, simultaneously for all
tensors with the other registers on $S$ and all $m\in[3]$,
\begin{equation}\label{eq:move}
 h(X_{p_m})\le
 \sum_{i\ne m}\left(\tfrac38 h(X_{a_i})+\tfrac18 h(X_{b_i})\right).
\end{equation}
\end{proposition}

We prove the proposition in Appendix~\ref{app:tree}. It allows
other registers at $p_m$ to stay there. Fix these prices throughout.

\section{Counting one mark per address}\label{sec:count}

An \emph{address} is a pair consisting of a column and a possible letter
in that column. At each address we use a tensor with two parameters,
a mode $c\in\{0,1\}$ known at all sites and an index $m\in[3]$ known
at $o$. For each $(c,m)$ fix any nonzero tensor with these labels.
Adjoin a symbol at each tip and a bit at each $p_i$. There are two
ways to place one mark.
\begin{itemize}
\item A \emph{tip mark} writes $m$ at one $v\in U_m$. The other tips
are blank and all three bits are zero.
\item A \emph{junction mark} leaves all tips blank and sets just the
bit at $p_m$ to one.
\end{itemize}
These registers are the only difference between the two placements
for fixed $(c,m)$.

Let $\gamma=(\gamma_{cmv})$ be a table of nonnegative integers
indexed by $c\in\{0,1\}$, $m\in[3]$ and $v\in U_m$. Write
$n=|\gamma|=\sum_{c,m,v}\gamma_{cmv}$. Let $\T(\gamma)$ be the sum
over all arrangements of tip marks on $n$ ordered addresses with these
counts, taking the product of the corresponding tensors. Set
\[
                   H(\gamma)=h(\T(\gamma)),\qquad H(0)=0 .
\]
Let $X_k(\gamma)$ be the analogous sum on $n+k$ addresses with these
tip counts and $k$ junction marks of unrestricted modes and indices.

At a single address, each $a_i$ can be selected or passive, and
$p_i,b_i$ are selected or passive together. The two endpoints still
act by separate local maps. Write $A$ for the indices of selected short tips
and $J$ for those of selected junctions. The center uses a fixed
map. We require the following two properties.
\begin{enumerate}
\item[(i)] If $|A|\ge2$, each tip-mark tensor separately maps to zero.
The sum over the six junction marks maps to zero unless
$A=J=[3]$, when it gives a fixed nonzero tensor $\R$ of price
$\Lambda$.
\item[(ii)] With all sites passive, the image $O(\gamma)$ of $\T(\gamma)$
has price $H(\gamma)$ for every $\gamma$.
\end{enumerate}
The first property tests repetitions. The second lets us recover the
price of all unused addresses.

\begin{lemma}\label{lem:count}
Suppose \textup{(i)} and \textup{(ii)} hold and that real numbers
$L_{cmv}$ satisfy
\begin{equation}\label{eq:terminal}
 H(\gamma)\le |\gamma|\Lambda+\sum_{c,m,v}\gamma_{cmv}L_{cmv}
 \qquad\text{for every }\gamma .
\end{equation}
Then
\[
 b\le K,\qquad
 K=\max_{c,m}\sum_{i\ne m}\left(\tfrac38 L_{cm a_i}
                                    +\tfrac18 L_{cm b_i}\right).
\]
\end{lemma}

\begin{proof}
Fix $q,k\ge1$ and $|\gamma|=(q-1)k$. We compare two prices for
$X_k(\gamma)$ on the $qk$ addresses of $[q]^k$.

\smallskip
\noindent\emph{Selecting words.}
Let $\W$ be an optimal family of size $N=N_q(k)$. Take a sum over
one word in $\W$ at each $a_i$ and one shared word in $\W$ at each
pair $p_i,b_i$, all six choices independent. The three single-site
sums cost zero and the three wires cost $9\log N$. Keep the words as
labels. A word selects precisely the addresses of its letters.

Fix the six words. At a letter repeated among the three short tips,
property (i) applies even with the prescribed counts. Indeed, fixing
all other addresses, each possible tip mark gives zero, and either
all six junction marks are allowed or none is. Thus a repetition
forces agreement of all six words in that column. In particular the
three short words form a legal triple, so they coincide. Now every
column has a repetition and the other three words also coincide with
them.

The $k$ selected addresses use all $k$ junction marks and give
$\R^{\otimes k}$. The others give $O(\gamma)$. Copy the common word
from $B$ to $o$ for free by \eqref{eq:ten}. All sites can now put
the selected addresses first in column order and sort the rest in
a fixed order. The result factors as
$\G_S(N)\otimes\R^{\otimes k}\otimes O(\gamma)$. Subtracting the input
wire prices and using (ii) gives
\begin{equation}\label{eq:lower}
                 \log N+k\Lambda+H(\gamma)\le h(X_k(\gamma)).
\end{equation}

\smallskip
\noindent\emph{Moving the marks.}
Split $X_k(\gamma)$ according to the six junction counts
$d=(d_{cm})$, with $\sum d_{cm}=k$. Independently for each $m$
choose $V_m\in U_m$ with
\[
     \Prob(V_m=a_i)=3/8,\qquad \Prob(V_m=b_i)=1/8 \quad (i\ne m),
 \qquad Z_{cmv}=d_{cm}\1_{\{V_m=v\}} .
\]
For fixed $d$, apply \eqref{eq:move} successively to the three entire
bit strings at $p_1,p_2,p_3$. Previously moved registers stay fixed.
The resulting bound is an average over placements of these strings
at $V_1,V_2,V_3$.

Each such placement is a local image of $\T(\gamma+Z)$. At $V_m$,
for each $c$, sum over choices of $d_{cm}$ occurrences of symbol
$m$ in mode $c$, blank them and emit their combined indicator
string. If two strings go to the same tip their symbols differ.
Restoring $m$ at each indicated position gives the unique preimage
and choice, so all coefficients are correct over $\kk$. There are
at most $(k+1)^6$ choices of $d$. The sum rule gives
\begin{equation}\label{eq:upper}
       h(X_k(\gamma))\le 60\log(k+1)+\max_d \E H(\gamma+Z).
\end{equation}

\smallskip
\noindent\emph{Increasing the alphabet.}
Define the potential
\[
  P(\gamma)=H(\gamma)-|\gamma|\Lambda-\sum_{c,m,v}\gamma_{cmv}L_{cmv}.
\]
It satisfies $P(0)=0$ and $P\le0$ by \eqref{eq:terminal}. Take a
maximizer in \eqref{eq:upper}. Since $\E\sum Z_{cmv}L_{cmv}\le kK$,
equations \eqref{eq:lower} and \eqref{eq:upper} yield
\[
 \log N_q(k)\le kK+60\log(k+1)+\E P(\gamma+Z)-P(\gamma).
\]
Choose an outcome with potential at least its expectation. Starting
at the empty table, repeat this choice at each $q=1,\ldots,Q$
to obtain the next table. Its size increases by $k$ at every step. Summation
gives
\[
     \sum_{q=1}^Q\log N_q(k)\le QkK+60Q\log(k+1).
\]
Concatenation gives $N_q(sk)\ge N_q(k)^s$, since a legal triple is
legal in every block. Apply the last bound at length $sk$, divide
by $sQk$ and let $s\to\infty$. For each $k$ the averages of
$k^{-1}\log N_q(k)$ over $1\le q\le Q$ are at most $K$. These
terms are nondecreasing in $q$, so every term is at most $K$.
\end{proof}

\section{Cancellation at a repeated letter}\label{sec:test}

We now specify the tensors and maps of Section~\ref{sec:count}.
Call branch $m$ distinguished. In addition to $c$ everywhere and
$m$ at $o$, write $I_i=\1_{\{i=m\}}$ and give
\[
   p_i\ \text{the record }\
   \begin{cases} I_i & (c=0),\\ m & (c=1),\end{cases}
   \qquad
   a_i\ \text{the flag }\ f_i=c(1-I_i).
\]
In mode one we call the distinguished branch \emph{omitted}.

Attach an outer wire with name $u_i$ on $a_ip_i$ and an inner wire
with name $r_i$ on $p_io$. Their alphabets are given below.
An entry $\cl D_3$ denotes a class of three names. Different class
labels, including primed and unprimed letters, give disjoint classes. We use the same names at every occurrence of a class.
In particular, $\cl Q=\cl L\sqcup\cl Z$ has three names.
\begin{center}
\begin{tabular}{ccccc}
\toprule
$c$ & branch & $u_i$ & classes of $r_i$ & positive fraction\\
\midrule
$0$ & $i=m$    & $[5]$ & $\cl D_3,\cl S_9,\cl L_1,\cl Z_2$ & $1/5$\\
$0$ & $i\ne m$ & $[5]$ & $\cl W_2,\cl R_5,\cl L_1,\cl Z_2$ & $1/5$\\
$1$ & $i=m$    & $[1]$ & $\cl L_1,\cl Z_2$ & $0$\\
$1$ & $i\ne m$ & $[3]$ & $\cl W'_3,\cl R'_3,\cl L_1,\cl Z_2$ & $1/3$\\
\bottomrule
\end{tabular}
\end{center}
An outer name is positive if it is $1$ and the branch is not omitted.
The positive inner classes are $\cl D,\cl W,\cl W'$. The two
fractions agree in each row. All six wires are independent.

\subsection*{The maps}
Every site retains its incident wire names. The following rules
specify all other outputs. A failed requirement sends the basis
entry to zero. Unspecified data are erased, with the same output
basis used across modes.

\smallskip
\noindent\emph{Center.}
A permutation of $\LZ$ in the three inner classes gives the tag
$\star$ in either mode. For the following triples give the tag $m$,
listing branch $m$ first and allowing the last two entries to be
exchanged.
\begin{equation}\label{eq:tags}
\begin{array}{c|ccccc}
 c=0 & \cl{DRR} & \cl{LRR} & \cl{SRW} & \cl{SZL} & \cl{ZZR}\\
 c=1 & \multicolumn{5}{l}{\cl Q\,\cl W'\,\cl R'}
\end{array}
\end{equation}
Reject every other triple.

\smallskip
\noindent\emph{Tips.}
A passive $a_i$ keeps its symbol and $f_i$. A selected $a_i$
requires a blank and a positive outer name. A passive $b_i$
keeps its symbol and $c$. A selected $b_i$ requires a blank.

\smallskip
\noindent\emph{Junctions.}
Let $e_i$ be the bit at $p_i$.
\begin{itemize}
\item A selected $p_i$ requires $e_i=I_i$, $u_i=1$ and
$r_i\in\cl Q$. If $c=0$ and $i=m$, it also requires $r_i\in\cl L$.
\item A passive $p_i$ with $e_i=0$ requires the two names to have
equal positivity status and keeps its record.
\item A passive $p_i$ with $e_i=1$ requires $c=0$, $i=m$,
$r_i\in\cl Z$ and $u_i\ne1$. It outputs the record $0$.
\end{itemize}
The last rule makes the two cases in the cancellation below have
identical records. All the rules are local. In particular $a_i$
recognizes omission from $c,f_i$.

\begin{lemma}\label{lem:test}
Property \textup{(i)} holds. In $\R$ all outer names equal $1$,
the tag is $\star$ and the inner names range once over all triples
whose classes form a permutation of $\LZ$. Each name appears at both
ends of its wire.
\end{lemma}
\begin{proof}
Suppose $|A|\ge2$. On a branch with inner name outside $\cl Q$,
the junction must be passive and cannot carry a mark. A negative
name there rules out selection of the short tip.

First exclude all tags in \eqref{eq:tags}. Two $\cl R$ entries
rule out two short tips. In $\cl{SRW}$ the entries $\cl S,\cl R$
do the same. In $\cl{ZZR}$ the distinguished $\cl Z$ cannot have
a selected junction or a selected short tip, and $\cl R$ rules
out another short tip. For $\cl{SZL}$ the distinguished $\cl S$
precludes a junction mark and a selected short tip there. Both
other short tips must then be selected. Their negative names force
both junctions to be selected as well, leaving no eligible tip for
a mark. In mode one the omitted branch and the $\cl R'$ branch
both rule out selection of their short tips.

It remains to consider $\star$. With a tip mark, $p_m$ is passive
since $e_m=0$. Its short tip cannot be selected. Both other short
tips and hence both other junctions must be selected, again leaving
no place for a tip mark. This proves the required vanishing
separately for each tip mark.

With a junction mark let $\ell$ be the unique index of $\cl L$.
In mode one the omitted short tip is passive, $p_m$ must be
selected and the other two short tips force their junctions to be
selected. Thus $J=[3]$. In mode zero every passive junction has
$u_i\ne1$, so at most one is passive.

If $p_h$ alone is passive, its class is $\cl Z$. Indeed, if it
were $\cl L$, then neither it nor either selected junction could
be distinguished. There are exactly two choices, $m=\ell$ and
$m=h$. They have the same names and the same outputs, including
record $0$ at $p_h$, by the last junction rule. They cancel in
characteristic two.

If all junctions are selected, all $u_i=1$. Mode zero requires
$m=\ell$. For $|A|=2$ it pairs with mode one omitting the unique
passive short tip. That tip has a blank and flag zero in both
terms, so they cancel. For $|A|=3$ only mode zero remains, with
one term for each of the stated name triples.
\end{proof}

\section{The price of the inner names}\label{sec:laws}

We use finite probability trees with rational transition probabilities.
Each leaf specifies three names $(D_1,D_2,D_3)$. At every split we
require that, for some $i$, the conditional distribution of $D_i$
be the same in every child. The choice of $i$ may depend on the
node. A type of a string is its list of symbol counts.

\begin{lemma}\label{lem:announce}
Let three sites lie at distance $u$ from $o$ on distinct stems.
Let $E$ be a set of triples and put
\[
   T_E=\sum_{(d_1,d_2,d_3)\in E}
       [d_1,d_2,d_3]_o \otimes [d_1]_1\otimes[d_2]_2\otimes[d_3]_3 .
\]
Suppose a probability tree as above takes values in $E$. For $n$
divisible by the leaf probability denominators, project $T_E^{\otimes n}$
at $o$ to the joint type prescribed by the tree. Its price is at least
\[
                nu\sum_{i=1}^3\ent(D_i)-O(\log(n+1)),
\]
where $\ent$ denotes Shannon entropy. If all marginals are uniform
on their full alphabets, $h(T_E)=u\sum_i\ent(D_i)$.
\end{lemma}

\begin{proof}
Let $V$ be the leaf. The center appends the sum over all compatible
leaf strings of the prescribed leaf type. Each such string occurs
exactly once because it determines its triples, even when several
leaves specify the same triple.

Order the internal nodes with parents first. At each node let $Y$ be
the child chosen, with a dummy value off that node, and let $B'$ be
the list of previous choices. For some $j$ the conditional mutual
information $I(Y;D_j\mid B')$ is zero. We transmit $Y^n$ from $o$
to the sites one at a time, with $j$ last.

Site $i$ knows $(D_i^n,(B')^n)$. Its list of possible strings $Y^n$
consistent with the joint type has size at most
$K_i=2^{n\ent(Y\mid D_i,B')}$ by the multinomial bound. A random
function into $[\lceil 2K_i\rceil]$ separates the true string from
the rest of this list with probability at least $1/2$, by the union
bound. There are at most exponentially many choices of the data
and true string. Hence a fixed collection of $O(n)$ functions
suffices for all of them, by independent trials and another union
bound. The center knows the data and sends the index of the first
successful function to the three sites by wires of total cost
$O(\log(n+1))$. Every current holder of $Y^n$ can form its function
value. Copy this common value to site $i$, which can now decode
$Y^n$. The auxiliary values and indices can be erased since they
were uniquely determined.

Starting with $o$, the successive widths are $0,u,2u,8u/3$.
The price increments per bit for copying are therefore at most
$u,u,2u/3$. As $j$ is last, the total cost for the node is at most
\[
 n\left(\tfrac{8u}{3}\ent(Y\mid B')-
                  u\sum_i I(Y;D_i\mid B')\right)+O(\log(n+1)).
\]
At the end all sites know $V^n$. Erasing the other data gives a
common label of price $(8u/3)n\ent(V)-O(\log(n+1))$ by the
multinomial estimate for its type class. Subtract the costs and
use the chain rule. The list of choices determines $V$ and conversely,
and $I(V;D_i)=\ent(D_i)$. This proves the lower bound. In the uniform
case divide by $n$ and let $n$ grow. The reverse bound follows by
filtering three full wires at $o$.
\end{proof}

We now specify the trees for the selected and passive
addresses. In every case, after choosing classes, draw the actual
names uniformly and independently in their classes, one coordinate
at a time. Each of these final splits preserves another coordinate.

\subsection*{The selected addresses}
Choose an index uniformly from $\{1,2\}$. Put $\cl L$ there
with probability $2/3$ and at index $3$ otherwise. The other two
classes are $\cl Z$. The first split preserves the third marginal
and the next preserves the unused index in $\{1,2\}$. All three
names are uniform on $\cl Q$. By Lemmas~\ref{lem:test}
and~\ref{lem:announce},
\begin{equation}\label{eq:return}
                       \Lambda=h(\R)=3g\log 3 .
\end{equation}

\subsection*{The passive addresses in mode zero}
List the distinguished branch first. Order the
other two branches uniformly at random. Choose a row with the indicated probability
and then a triple in that row with probabilities $2/3,1/3$.
\begin{center}
\begin{tabular}{cccc}
\toprule
Row probability & $2/3$ & $1/3$ & preserved coordinate in the row\\
\midrule
$6/20$  & $\cl{DRR}$ & $\cl{ZZR}$ & $3$\\
$1/20$  & $\cl{LRR}$ & $\cl{LZZ}$ & $1$\\
$12/20$ & $\cl{SRW}$ & $\cl{SZL}$ & $1$\\
$1/20$  & $\cl{ZRZ}$ & $\cl{LZZ}$ & $3$\\
\bottomrule
\end{tabular}
\end{center}
The choice of order preserves the first marginal. The row choice
preserves the middle marginal, which is $(2/3,1/3)$ on
$(\cl R,\cl Z)$. Averaging the rows and the two orders gives
\[
 \begin{array}{c|c|c}
 &\text{classes}&\text{probabilities}\\ \hline
 i=m &(\cl D,\cl S,\cl L,\cl Z)&(3,9,1,2)/15\\
 i\ne m &(\cl W,\cl R,\cl L,\cl Z)&(2,5,1,2)/10 .
 \end{array}
\]
Thus all actual names are uniform on their alphabets.
Crucially, every triple tagged $\star$ in this tree has
$r_m\in\cl L$.

\subsection*{The passive addresses in mode one}
Choose with equal probabilities the pairs of classes
$\cl W'\cl R'$, $\cl R'\cl W'$ and $\cl Q\cl Q$ on the two
branches other than $m$. In the first two cases choose the
omitted name uniformly on $\cl Q$. In the third use the tree
for the selected addresses on all three branches. The first split
preserves the omitted marginal. Each other branch has probability
$1/3$ in each of $\cl W',\cl R',\cl Q$, so again every name
is uniform on its alphabet.

\section{Unused addresses retain their price}\label{sec:passive}

\begin{lemma}\label{lem:passive}
For every table $\gamma$ one has $h(O(\gamma))=H(\gamma)$.
\end{lemma}

\begin{proof}
The empty case is immediate. Put $n=|\gamma|>0$,
$n_{cm}=\sum_v\gamma_{cmv}$ and $n_c=\sum_m n_{cm}$.
Let $F(\gamma)$ be $\T(\gamma)$ with the name wires omitted.
For branch $i$ let $\alpha_i,\beta_i$ be the sums over the $n$
addresses of the logarithms of the outer and inner alphabet sizes,
respectively. Let $\theta_i$ be the corresponding sum of binary
entropies of the positive fractions in Section~\ref{sec:test}.
All these sums depend only on $\gamma$.

In the input both ends of each wire know the alphabet at each
address. In particular the outer size in mode zero is always five.
Each product alphabet has fixed cardinality, so its two ends can
renumber the strings locally to separate the full wire from the
remaining tensor. Thus
\begin{equation}\label{eq:input}
        H(\gamma)=h(F(\gamma))+\sum_i(\alpha_i+g\beta_i).
\end{equation}
The upper bound for $h(O(\gamma))$ follows by restriction.
We prove the lower bound on a power $s$ chosen divisible by all
denominators of the probability trees.

\smallskip
\noindent\emph{Recovering the distinguished branch.}
The long tips keep the full mode string. Copy it everywhere at
zero cost by \eqref{eq:ten}. In mode one the junctions share $m$,
which can be copied to $o$ along their connecting paths. Throughout
this argument a string confined to one mode is padded elsewhere by
a fixed dummy symbol. Only tip marks occur, so no junction has used
the rule for a passive bit equal to one.

In mode zero the center knows $m$ on every address tagged with an
index. At each $p_i$ impose by projection that exactly $s n_{0i}/15$
mode-zero addresses have $I_i=1$ and $r_i\in\cl L$. At $o$ impose that
\[
 \#\{\text{mode-zero index tags with }r_m\in\cl L\}
   +\#\{\text{mode-zero stars}\}=s n_0/15 .
\]
The sum of the three junction counts equals the number of mode-zero
addresses with $r_m\in\cl L$. Hence every surviving mode-zero star
has $\cl L$ at the distinguished branch. The center can recover
$m$ there as well.

The center now imposes the joint type of the appropriate passive
tree from Section~\ref{sec:laws} on the inner names for each
pair $(c,m)$ separately. Every string of states in
$F(\gamma)^{\otimes s}$ admits exactly the choices prescribed by
these joint types and the local status constraints. Indeed, the
mode-zero tree has probability $1/15$ of $\cl L$ at the distinguished
branch, with every star included in that event. Thus the preliminary
projections preserve all the desired terms. The retained records
jointly determine $m$, the tip marks are intact and the wire names
remain visible, so no two terms have merged.

\smallskip
\noindent\emph{Separating the outer wires.}
For each branch and pair $(c,m)$, the string of positive and negative
statuses has the counts given by the common positive fraction.
For an alphabet of size $d$ with positive fraction $p$, over $t$
positions with these counts, the number of name strings with any
fixed such status string is
\[
                 (dp)^{tp}\big(d(1-p)\big)^{t(1-p)}
                      =2^{t(\log d-\ent_2(p))},
\]
where $\ent_2$ is binary entropy and empty classes are omitted.
Consequently we may split off an independent outer wire of size
$2^{s(\alpha_i-\theta_i)}$ on $a_ip_i$, retaining the status
string at $a_i$. Both ends know the outer alphabets and statuses.

Temporarily supply a wire of size $2^{s(\beta_i-\theta_i)}$ on
the same edge. This is the number of inner name strings within
the specified status classes before the joint type restriction.
At $p_i$ match the temporary index to the rank of its actual
inner string in this list, in a fixed order. The match is unique.
Erase both the inner names and the temporary index at $p_i$,
keeping its state record. Now $a_i$ has the status and the index,
and $o$ has the inner names.

\smallskip
\noindent\emph{Moving the remaining registers.}
Fix rational $0<\eps<g$. At $z_i\in[o,p_i]$ a distance $\eps$
from $o$, give a copy of the full $(c,m)$ string from $o$. These
three copies cost at most $3sn\eps\log 6$. Keep them fixed.
Excluding the separated wires, write $Y_a,Y_z,Y_o$ for the tensor
with only the status and index registers placed respectively at
the $a_i$, the $z_i$, or together at $o$.

At $o$ these registers and the inner names can be generated
locally from the pair string and projected back to a single
compatible choice. Thus $h(Y_o)$ is the price of the state tensor
with the three copies and is at least $s h(F(\gamma))$. At each
$z_i$ the pair string determines the inner alphabet at every
address. The status and index decode the actual inner string.
The center and these three sites can sort by $(c,m)$, keeping
the original order within each pair. This separates the augmented
state tensor from a fixed product of the projected tensors in
Lemma~\ref{lem:announce}, one for each nonempty pair. Uniform
marginals therefore give
\[
       h(Y_z)\ge h(Y_o)+s\eps\sum_i\beta_i-O_\eps(\log(s+1)).
\]
By joint convexity,
\[
       h(Y_z)\le \left(1-\frac{\eps}{1+g}\right)h(Y_o)
                         +\frac{\eps}{1+g}h(Y_a).
\]
Combining and accounting for the separated and temporary wires gives
\begin{align*}
 s h(O(\gamma))
 &\ge h(Y_a)+s\sum_i(\alpha_i-\beta_i)-3sn\eps\log 6\\
 &\ge s h(F(\gamma))+s\sum_i(\alpha_i+g\beta_i)
                 -3sn\eps\log 6-O_\eps(\log(s+1)).
\end{align*}
Divide by $s$, let $s$ grow along the chosen multiples, and then
let $\eps$ decrease to zero. Equation~\eqref{eq:input} proves the claim.
\end{proof}

\section{The cost of placing the marks}\label{sec:cost}

We prove \eqref{eq:terminal} by constructing $\T(\gamma)$.
For any prescribed counts $n_x$ the number of strings of that type
is at most $\prod_x p_x^{-n_x}$ for every positive probability
vector $(p_x)$. Indeed, each string has probability $\prod_x p_x^{n_x}$
under independent draws. We use this bound on the labels of wires.
Sending a string known at one end means supplying the wire and
matching its label there. A local choice among several strings is
a sum over those strings.

\subsection*{Modes and names}
Supply the mode string as a common label on $S$ with counts $n_0,n_1$.
Using $\rho_0=5/9$, $\rho_1=4/9$ costs at most
$-10\sum_c n_c\log\rho_c$ by \eqref{eq:ten}. All sites can now order
the addresses by mode and undo the ordering at the end.

By \eqref{eq:input} the name wires cost $\Lambda+C_c$ per address
in mode $c$. The alphabet sizes in Section~\ref{sec:test} give
\begin{align*}
 C_0 &=3\log 5+g\log(15\cdot 10^2)-\Lambda
      =3\log5+\tfrac34\log(500/9),\\
 C_1 &=2\log3+g\log(3\cdot9^2)-\Lambda
      =\tfrac72\log3 .
\end{align*}

\subsection*{Junctions}
Let $j$ be the index of the branch receiving the tip mark, so
$j\ne m$. Write $n_{cmj}=\gamma_{cm a_j}+\gamma_{cm b_j}$
for the prescribed counts of $(m,j)$ in mode $c$.

In mode zero the center chooses the string of pairs $(m,j)$
with these counts. It sends to $p_i$ a symbol $\ast$ if $i=m$,
the value $m$ if $i=j$, and a blank otherwise. Each junction
can read $I_i$ and knows whether it must send a mark. At each
junction use probabilities $1/3$ for $\ast$, $1/3$ for a blank
and $1/6$ for each of the two possible indices. The three
probabilities multiply to $1/54$ at every address. Each string
has prescribed counts, so the total cost per address is at most
\[
                               J_0=g\log54 .
\]

In mode one share the $m$ string of counts $(n_{1m})_{m=1}^3$
among the center and three junctions. This costs at most $2\log3$
per address, since $8g/3=2$.
For each $m$ the two other junctions share a binary string of
length $n_{1m}$ specifying which of them receives the mark at
each such address. Restrict to the prescribed counts of the two
choices. These wires have length $2g$, so the cost per address is
at most
\[
                              J_1=2\log3+2g .
\]

\subsection*{Tips}
Each receiving junction chooses which of its marks go to the short tip
and which to the long tip, separately for each $m$, in the numbers
specified by $\gamma$. Send the symbol and flag to the short tip and
the symbol to the long tip. The following table gives the probabilities
used to count the strings. A marked tip at branch $i$ has two possible
symbols $m\ne i$. At a short tip in mode one the flag distinguishes
an omitted blank from an ordinary blank.
\begin{center}
\begin{tabular}{lccc}
\toprule
 & omitted blank & ordinary blank & each mark\\
\midrule
Short, mode zero & --- & $3/4$ & $1/8$\\
Short, mode one  & $1/3$ & $5/12$ & $1/8$\\
Long, either mode & --- & $11/12$ & $1/24$\\
\bottomrule
\end{tabular}
\end{center}
For a long tip all blanks count together. Let $Q_{ca}$ and $Q_{cb}$
be the products of the six probabilities, each raised to the length
of its edge, when the mark is short and long respectively. Then
\begin{equation}\label{eq:prob}
\begin{aligned}
 Q_{0a}&=(3/4)^2(1/8)(11/12)^9,&
 Q_{0b}&=(3/4)^3\,w,\\
 Q_{1a}&=(1/3)(5/12)(1/8)(11/12)^9,&
 Q_{1b}&=(1/3)(5/12)^2\,w,
\end{aligned}
\qquad w=\big((1/24)(11/12)^2\big)^3 .
\end{equation}
All the strings have fixed counts. Each final placement determines
the mode, the pair $(m,j)$ and the choice of tip at every address.
Thus erasing the auxiliary choices leaves each term once. With
$t(a_i)=a$ and $t(b_i)=b$ we have proved \eqref{eq:terminal} for
\begin{equation}\label{eq:cost}
          L_{cmv}=C_c+J_c-10\log\rho_c-\log Q_{c,t(v)} .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Lemmas~\ref{lem:test} and~\ref{lem:passive} give properties
\textup{(i)} and \textup{(ii)}. In Lemma~\ref{lem:count} the total
weights on short and long tips are $3/4$ and $1/4$. Hence
$b\le\max(K_0,K_1)$, where
\[
 K_c=C_c+J_c-10\log\rho_c-\tfrac14\log(Q_{ca}^3Q_{cb}).
\]
Substituting \eqref{eq:prob} and the values above yields
\begin{align*}
 2^{4K_0}&=\frac{5^{12}\cdot 3000^3}{(5/9)^{40}Q_{0a}^3Q_{0b}}
            =\frac{2^{111}\cdot 3^{110}}{5^{19}\cdot 11^{33}}<2^{128},\\
 2^{4K_1}&=\frac{2^6\cdot 3^{22}}{(4/9)^{40}Q_{1a}^3Q_{1b}}
            =\frac{2^{20}\cdot 3^{147}}{5^5\cdot 11^{33}}<2^{128}.
\end{align*}
Thus $b<32$. By Lemma~\ref{lem:fill}, a sunflower-free family of
$k$-sets has size at most $2^{kb}<2^{32k}$. This proves the theorem.
\end{proof}

\appendix
\section{A simultaneous harmonic inequality}\label{app:tree}

We prove Proposition~\ref{prop:move}. We need a single system of
prices for all three choices of the moving register. We construct it
by placing the ten sites in the valued disk of
\cite[Section~4.3]{Gren} and \cite[Sections~7.1--7.3]{MM}.

\subsection*{Disk comparisons}
We state the inputs in the normalization of \cite{Gren}. The field of
centers is $\mathcal K=\operatorname{Frac}(\kk(\mathcal U)[t^{\mathbb Q}])$ with the valuation
$\nu(t^r)=r$, trivial on $\kk(\mathcal U)$, and $\nu(0)=+\infty$.
Here $\mathcal U$ is an uncountable set of independent variables. A
variable is fresh if it is absent from the fixed data of the test.
An element of nonnegative valuation is called integral. For rational
depths $h,h'\le1$ the disk points satisfy
\begin{equation}\label{eq:disk}
 d(P(z,h),P(z',h'))=h+h'-2\min\{h,h',\nu(z-z')\}.
\end{equation}
Write $\hd$ for the disk prices, in the same units as these distances.
The following comparisons hold for every fixed nonzero tensor over
$\kk$ on a finite list whose centers are affine in a parameter $c$.

\begin{enumerate}
\item At fixed depths, specializing $c$ from a fresh variable $v$
to any integral element cannot increase price. Translation of $v$
by a fixed integral element preserves the generic price, by
specialization in the two directions with independent fresh variables.
\item From $c=v$ take inner ends $c=\xi_j+t^{L_j}v$ with integral
$\xi_j$ of distinct residues and an outside end $c=t^{-L_\infty}v$.
All lengths are positive rationals. If each starting depth is the
average of its end depths with weights proportional to $1/L_j$,
including the outside end, then the starting price is at most the
same average of the end prices. With one inner end at zero this
gives convexity along $c=t^r v$ for depths affine in $r$.
\item Such a comparison extends to an added point on a segment
between two sites if its two distances to the endpoints each
satisfy the same averaging identity \cite[Lemma~5.2]{MM}.
\end{enumerate}

\subsection*{A comparison at the outside end}
Choose distinct $\alpha_1,\alpha_2,\alpha_3\in\kk$, two distinct
nonzero $\beta_a,\beta_b\in\kk$ and independent fresh variables $u,v$.
At small positive rational scale $\lambda$ place the ordinary sites at
\begin{equation}\label{eq:sites}
\begin{aligned}
 o&=P(0,0),&
 p_i&=P(\alpha_i,\lambda g),\\
 a_i&=P(\alpha_i+\beta_a t^{\lambda g}u,\lambda(g+1)),&
 b_i&=P(\alpha_i+\beta_b t^{\lambda g}u,\lambda(g+3)).
\end{aligned}
\end{equation}
The distances are those in Section~\ref{sec:tree} multiplied by
$\lambda$. For a fixed tensor with an additional register define
\[
 F(\lambda)=\hd(X_{P(v,\lambda g)}),\qquad
 B(\lambda)=\hd(X_{P(0,-\lambda g)}).
\]
We claim
\begin{equation}\label{eq:outside}
       \limsup_{\lambda\downarrow0} B(\lambda)/\lambda
         \le \lim_{\lambda\downarrow0} F(\lambda)/\lambda ,
\end{equation}
with rational limits throughout. The right side exists and is finite.
Indeed $F$ is convex by the second comparison with parameter
$t^{\lambda g}u$, since the additional center $v$ is fixed.
All sites coincide at zero, so $F(0)=0$ and $F\ge0$.

Fix rational $\lambda_0>0$ with $\lambda_0(g+3)<1$. For rational
$0<R<\lambda_0g$ put
\[
                  y_R=P(t^{-R}v,\lambda_0g-2R).
\]
This point is at distance $\lambda_0g$ from $o$. Let $D_R$ be the
price with ordinary sites fixed at scale $\lambda_0$ and additional
register at $y_R$. It tends to $F(\lambda_0)$ as $R\downarrow0$.
Indeed the price is finite and convex as a function of signed $R$
in a rational interval around zero, now with $v$ fresh.

Keep $y_R$ fixed, vary $\lambda$ from zero to $\lambda_0$ and put
the additional register on $[o,y_R]$ at distance $\lambda g$ from
$o$. Its price is convex in $\lambda$. To see this, include the
fixed endpoints in the test with parameter $t^{\lambda g}u$ and
apply the third comparison, since the two distances are $\lambda g$
and $(\lambda_0-\lambda)g$. The price at zero is zero, as the
unused endpoint has a trivial register. For $\lambda g\le R$ the
point on the segment is $P(0,-\lambda g)$ by \eqref{eq:disk}.
Consequently
\[
         B(\lambda)/\lambda\le D_R/\lambda_0
                 \qquad (0<\lambda g\le R).
\]
Take the upper limit as $\lambda\downarrow0$, then let $R\downarrow0$
and finally $\lambda_0\downarrow0$. This proves \eqref{eq:outside}.

\subsection*{The branch and center comparisons}
At scale $\lambda$ write $A_i=\hd(X_{a_i})$, $B_i=\hd(X_{b_i})$ and
\[
          F_i=\hd(X_{P(\alpha_i+t^{\lambda g}v,\,2\lambda g)}).
\]
Starting at $F_i$, take inner ends $\beta_a u+t^\lambda v$ and
$\beta_b u+t^{3\lambda}v$ for the variable $v$, and the outside end
$t^{-\lambda g}v$. At the two inner ends use the tip depths in
\eqref{eq:sites}. The extra point then coincides with the corresponding
tip. At the outside end use depth $\lambda g$, giving price $F$
by translation of the fresh variable. The depth changes divided by
the respective lengths are $1-g,(3-g)/3,-1$, with sum zero.
The second comparison gives
\begin{equation}\label{eq:branch}
                      \tfrac83 F_i\le A_i+\tfrac13 B_i+\tfrac43 F .
\end{equation}

Fix $m$ and write $\{i,j\}=[3]\setminus\{m\}$. Starting at $F$,
use inner ends $\alpha_i+t^{\lambda g}v$ and $\alpha_j+t^{\lambda g}v$
at depth $2\lambda g$, and outside end $t^{-\lambda g}v$ at depth
$-\lambda g$. The outside point equals $P(0,-\lambda g)$.
The lengths are equal and the depth slopes are $1,1,-2$. Hence
$3F\le F_i+F_j+B$. Specialize $v$ to $\alpha_m$ and use
\eqref{eq:branch} to obtain
\begin{equation}\label{eq:finite}
       \hd(X_{p_m})\le F
          \le \frac{3A_i+B_i+3A_j+B_j}{8}+(B-F).
\end{equation}
By \eqref{eq:outside} the last error has nonpositive upper limit
after division by $\lambda$. The ordinary sites are the same for
all three choices of $m$.

\subsection*{Passing to one system of prices}
Include the rational subdivisions of the edges at their corresponding
points on the disk segments. For each finite sublist the price of
a common bit divided by $\lambda$ tends to \eqref{eq:width}.
For leaves this follows from \cite[Proposition~6.1]{Gren}, which
allows arbitrary integral centers with the prescribed meeting
valuations, and the shift of the first meeting to depth zero in
\cite[Section~8]{Gren}. For an interior point attach a pendant
of unscaled length $\eta>0$ using a new coefficient at its
branching depth. The original centers and paths stay fixed.
Moving a bit between each point and its new leaf by a wire changes
the divided price by at most the sum of the pendant lengths.
First let $\lambda\downarrow0$ and then let the lengths tend to
zero, using continuity of \eqref{eq:width} in the distances.

For every fixed nonzero tensor the divided prices are bounded by
transporting all registers from one site by wires. The field $\kk$
and the set of marked sites are countable, so a diagonal subsequence
gives limits for all finite tensors. On each finite list of positive
width the divided price of the full common bit tends to that width.
Normalizing by the full bit price gives spectral points, whose
identities and monotonicity pass to the limit. The resulting prices
are compatible. Dividing \eqref{eq:finite} by $\lambda$ and taking
this same limit proves \eqref{eq:move} for all three branches.
\hfill$\square$

\bigskip
\pdfbookmark[1]{Conjecture}{conjecture}
\begin{conjecture}
For every positive integer $k$,
\[
                        f(3,k)\le (\sqrt{10})^k .
\]
\end{conjecture}

\end{document}